\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,geometry,xcolor,fancyhdr,booktabs,graphicx,hyperref}
\definecolor{ink}{RGB}{23,48,75}
\definecolor{accent}{RGB}{0,99,98}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdfauthor={Project initiated by boring. AI-generated manuscript using OpenAI Codex},pdfsubject={Research note initiated by boring},
 pdftitle={A sharp uniform negative shift for rising-factorial Toeplitz polynomials}}
\fancypagestyle{opening}{\fancyhead{}}
\newtheoremstyle{rn}{7pt}{6pt}{\itshape}{}{\color{ink}\bfseries}{.}{.55em}{}
\theoremstyle{rn}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\NN}{\mathbb Z_{\ge 0}}
\newcommand{\RR}{\mathbb R_{\ge 0}}
\newcommand{\T}{T_{n,r}}
\newcommand{\HH}{H_{n,r}}
\newcommand{\FF}{F_{n,r}}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\lead}[1]{\noindent\textbf{\color{ink}#1}\enspace}
\begin{document}
\thispagestyle{opening}
\noindent{\small\color{accent}\textsc{Combinatorial analysis \enspace / \enspace Polynomial inequalities}}\par
\vspace{5pt}
\noindent{\color{ink}\LARGE\bfseries A sharp uniform negative shift for\\[3pt] rising-factorial Toeplitz polynomials\par}
\vspace{6pt}
\noindent{\color{ink}\textbf{boring} (project initiator)\quad
   \textbar\quad AI-generated with OpenAI Codex}\par
\vspace{2pt}
\noindent{\color{accent}\rule{\linewidth}{0.7pt}}
\begin{quote}\small
\textbf{Abstract.}
We prove the shifted coefficient conjecture in Eriksson's second open
problem. For positive $a,b$, every central truncation of the rising-factorial
difference has nonnegative coefficients after the substitution
$x\mapsto x-\min(a,b,1)$. We classify all missing coefficients.
If the smaller parameter is fixed and the larger one may vary, the shift
is best possible, even for positive strictly log-concave input.
The proof pairs boundary terms in a finite binomial expansion.
\end{quote}
\sect{The shift and its quantifiers}
Write $(z)_k=\prod_{\ell=0}^{k-1}(z+\ell)$, with $(z)_0=1$.
For $n\ge2$ and $1\le r\le\lfloor n/2\rfloor$, put
\begin{align}
 \HH(A,B)&=\sum_{k=r}^{n-r}\binom nk(A)_k(B)_{n-k},\notag\\
 \T(x,a,b)&=\HH(x+a,x+b)-\HH(x,x+a+b). \label{eq:def}
\end{align}
The symmetry of $\HH$ makes the order of $a,b$ immaterial.
Eriksson \cite[Sec.~6, question~2, p.~18]{E} asked whether these blocks
retain nonnegative coefficients at a proposed negative shift.
This question links the unit-shift theorem of Karp \cite[Thm.~1]{K}
to the unshifted positivity result of \cite[Thm.~1.1]{E}.

\begin{thm}\label{th:main}
Let $0<a\le b$ and $g=\min(a,1)$. For every admissible $n,r$ and
$0\le t\le g$,
\[
 \T(x-t,a,b)\in\RR[x],\qquad
 [x^{n-2}]\T(x-t,a,b)=ab\,n\binom{n-1}{r-1}(n-2r+1).
\]
Its degree is $n-2$. All coefficients from degree zero through $n-2$
are positive with one exception. The constant term vanishes precisely
when $a=t=1$ and $r\ge2$.
\end{thm}
\begin{thm}\label{th:sharp}
For each fixed $a>0$, the set of all $t\ge0$ for which
$\T(x-t,a,b)\in\RR[x]$ for \emph{every} $b\ge a$ and all $n,r$
is exactly $[0,\min(a,1)]$. If $a\ge1$, the same interval is exact
for each fixed $b\ge a$.
\end{thm}
For $a<1$ the upper bound is uniform in $b$. Our proof in this range
allows $b$ to grow. We make no claim of pointwise optimality for each
such pair. Section~\ref{sec:q} gives the corresponding weighted result.

\smallskip
\lead{Proof idea.}
At the proposed shift one of the arguments in the subtracted sum
is $x-g$. Expanding products containing that argument directly can
introduce negative coefficients. We first cancel the common interior
of two sums. The remaining terms contain $(1-g)_k$, which is
nonnegative throughout the required range.

\newpage
\sect{A finite transfer identity}
Fix $n,r$ and suppress their subscripts where convenient. A transfer
of size $h$ changes the arguments from $(U-h,V)$ to $(U,V-h)$.
We keep the two endpoints $U,V$ independent. Define
\begin{equation}\label{eq:R}
 R_{ij}(U,V)=(U)_i(V)_i
   \sum_{\ell=i}^{j-1}(U+i)_{\ell-i}(V+\ell+1)_{j-1-\ell}
 \qquad(0\le i<j).
\end{equation}
Changing one factor at a time in a product gives
\[
 (V-U)R_{ij}(U,V)=(U)_i(V)_j-(U)_j(V)_i.
\]
Thus $R_{ij}$ is symmetric and has nonnegative integer coefficients.
Set $m=n-i-j$ in each summand below and put
\begin{equation}\label{eq:F}
 \FF(U,V,C)=
 \sum_{i=0}^{r-1}\ \sum_{j=r}^{n-r}
 \frac{n!}{i!\,j!\,m!}\,(C)_{m-1} R_{ij}(U,V).
\end{equation}
Here $m\ge1$, and $F$ belongs to $\NN[U,V,C]$.

\begin{lem}\label{lem:transfer}
As a polynomial identity in $U,V,h$,
\begin{equation}\label{eq:transfer}
 H(U,V-h)-H(U-h,V)=h(V-U)F(U,V,1-h).
\end{equation}
In particular, this identity is coefficientwise nonnegative in $x$
when $0\le h\le1$, $U=x+c$, $V=x+d$, and $0\le c\le d$.
\end{lem}
\begin{proof}
Expand the shifted factor in each term by the binomial identity
$(W-h)_s=\sum_{q=0}^s\binom sq(W)_{s-q}(-h)_q$.
Writing $I=\{r,\ldots,n-r\}$, the difference becomes
\[
 \sum_{i+j+m=n}\frac{n!}{i!\,j!\,m!}
 (-h)_m(U)_i(V)_j
 \bigl(\chi_I(i)-\chi_I(j)\bigr),
\]
where all indices are nonnegative and $\chi_I$ is the indicator of $I$.
If $j\in I$ and $i\notin I$,
then $i\le n-j\le n-r$ forces $i<r$. Pair this term with its
transpose. Their combined contribution is
\[
 \frac{n!}{i!\,j!\,m!}\,h(1-h)_{m-1}
 \bigl((U)_i(V)_j-(U)_j(V)_i\bigr).
\]
These pairs are precisely the rectangle in \eqref{eq:F}.
Equation~\eqref{eq:R} now gives \eqref{eq:transfer}.
\end{proof}

\lead{The highest degree.}
For $U=x+c,V=x+d$ and fixed $C$, the degree of $R_{ij}$ is
$i+j-1=n-m-1$. Only $(i,j)=(r-1,n-r)$ has $m=1$.
Consequently the coefficient of $x^{n-2}$ in $F$ is
\begin{equation}\label{eq:top}
 L_{n,r}=\frac{n!(n-2r+1)}{(r-1)!\,(n-r)!}.
\end{equation}
Taking the coefficient of $h$ in \eqref{eq:transfer} also gives
$H_U-H_V=(V-U)F(U,V,1)$, the differential identity of
\cite[Thm.~2.3]{E}. The free variable $1-h$ permits a finite shift.
\newpage
\sect{Positive coefficients after shifting}
We give a short self-contained proof of the unshifted ingredient.
It also explains why ordinary multivariate positivity survives an
intermediate step of the argument.

\begin{lem}\label{lem:ordinary}
There is a $G\in\NN[x,u,v]$ such that
$\T(x,u,v)=uvG(x,u,v)$. For $u,v>0$ the constant term in $x$
of $G$ is positive. Its leading term in $x$ is $L_{n,r}x^{n-2}$.
\end{lem}
\begin{proof}
Write $H(U,V)=P(U+V,UV)$ using symmetry. By the last identity
on the preceding page and polynomial cancellation,
\[
 P_2(U+V,UV)=F(U,V,1),
\]
where $P_2$ means differentiation in the second variable.
The two pairs in \eqref{eq:def} have the same sum $2x+u+v$ and
their products differ by $uv$. Interpolating the products gives
\begin{equation}\label{eq:matrix}
 G=\int_0^1 F(U_s,V_s,1)\,ds,\quad
 M_s=\begin{pmatrix}x+u&(1-s)u\\v&x+v\end{pmatrix},
\end{equation}
where $U_s,V_s$ are the eigenvalues of $M_s$. Indeed, its determinant
is $x(x+u+v)+suv$ and its trace is the required sum.

For $0\le s\le1$, both $\det M_s$ and all entries of $M_s$ have
nonnegative coefficients. A symmetric pair $U_s^pV_s^q+U_s^qV_s^p$
with $p>q$ is $(\det M_s)^q\operatorname{tr}(M_s^{p-q})$.
Diagonal monomials are powers of $\det M_s$. Applying this to the
symmetric polynomial $F$ proves coefficientwise nonnegativity.
Integrality follows from $uvG=\T(x,u,v)$ in the integer polynomial ring.
At $x=0$, $u,v>0$, $s>0$, both eigenvalues are positive by the trace,
determinant and discriminant $(u-v)^2+4(1-s)uv$. Hence the integral
has positive constant term. Both eigenvalues translate by $x$, so
\eqref{eq:top} gives the leading term.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
It suffices to treat $t=g$, since replacing $x$ by $x+g-t$ preserves
nonnegativity and makes all coefficients through the degree positive
if $t<g$. Put $u=a-g$, $v=b-g$, $D=g+u+v$. Inserting
$H(x,x+u+v)$ in the difference and using Lemma~\ref{lem:transfer} gives
\begin{equation}\label{eq:split}
 \T(x-g,a,b)=uvG(x,u,v)+gD F(x,x+D,1-g).
\end{equation}
Both terms are nonnegative coefficientwise, and $uv+gD=ab$.
In the $m=1$ summand of $F$, the choice $\ell=i=r-1$ gives
$(x)_{r-1}(x+D)_{r-1}(x+D+r)_{n-2r}$ up to a positive factor.
This supplies every positive degree through $n-2$ and also the
constant when $r=1$. For $g<1$ the pair $i=0,j=n-r$ with $\ell=0$
adds a positive constant. For $g=1$ only $m=1$ survives in $F$,
so its constant vanishes for $r\ge2$. In that case the first term
restores it exactly when $a>1$, by Lemma~\ref{lem:ordinary}.
\end{proof}

\lead{The unit boundary.}
For $a=1$ the single surviving pair in \eqref{eq:F} makes the
vanishing particularly transparent. With $d=n-2r+1$ we obtain
\[
 T_{n,r}(x-1,1,b)=\frac{n!\,(x)_{r-1}(x+b)_{r-1}}{(r-1)!(n-r)!}
 \left((x+b+r-1)_d-(x+r-1)_d\right).
\]
For $b=1$ the difference simplifies, giving
$T_{n,r}(x-1,1,1)=L_{n,r}(x)_{r-1}(x+1)_{n-r-1}$.

\newpage
\sect{Why the uniform bound cannot increase}
\begin{proof}[Proof of Theorem~\ref{th:sharp}]
For a polynomial $B$, the condition $B(x-t)\in\RR[x]$ implies
$B(-\eta)\ge0$ whenever $\eta\le t$, by evaluation at $x=t-\eta$.
It suffices, given $t>g$, to find $g<\eta\le t$ and an admissible
block with $\T(-\eta,a,b)<0$.

\smallskip
\noindent\textit{Case 1. $0<a<1$.}
Choose $a<\eta<\min(t,1)$. Both $(a-\eta)_m$ and $(-\eta)_m$
are negative for $m\ge1$. Their ratio satisfies
\[
 \frac{(a-\eta)_m}{(-\eta)_m}
  =\frac{\eta-a}{\eta}
     \prod_{j=1}^{m-1}\left(1+\frac{a}{j-\eta}\right)
  \ge\frac{\eta-a}{\eta}
     \left(1+a\sum_{j=1}^{m-1}\frac1j\right).
\]
Choose $m$ so that this exceeds one.
The single central summand at $n=2m,r=m$ gives
\[
 \frac{T_{2m,m}(-\eta,a,b)}{\binom{2m}{m}}
   =(a-\eta)_m(b-\eta)_m-(-\eta)_m(a+b-\eta)_m .
\]
As a polynomial in $b$, its leading coefficient is
$(a-\eta)_m-(-\eta)_m<0$. Thus all sufficiently large $b$ work.

\smallskip
\noindent\textit{Case 2. $1\le a\le b$, with $b$ fixed.}
Choose $1<\eta<\min(t,2)$, so $d=a+b-\eta>0$.
For $n\ge4$ define the omitted edge pair
$E_n(p,q)=(p)_n+nq(p)_{n-1}$. The full sum is $(p+q)_n$.
Removing the two pairs of edge terms therefore yields
\begin{align*}
 T_{n,2}(-\eta,a,b)
   ={}&E_n(d,-\eta)+E_n(-\eta,d)\\
      &-E_n(a-\eta,b-\eta)-E_n(b-\eta,a-\eta).
\end{align*}
For every fixed $p<d$, $(p)_n/(d)_n\to0$. It either vanishes
eventually or has a tail product of factors $1-(d-p)/(d+j)$
in $(0,1)$, whose deficits have divergent sum.
Since $n/(d+n-1)\to1$, also $E_n(p,q)/(d)_n\to0$ for fixed $q$.
The sole surviving edge gives
\[
 \lim_{n\to\infty}\frac{T_{n,2}(-\eta,a,b)}{(d)_n}
   =\lim_{n\to\infty}\left(1-\frac{n\eta}{d+n-1}\right)
   =1-\eta<0 .
\]
This proves the upper bounds. Theorem~\ref{th:main} supplies the lower bounds.
\end{proof}

\lead{Small witnesses.}
The table gives exact constant terms beyond the proposed boundary.
In the first row, the ratio in Case~1 is already $7/5$ at $m=3$.
The second row follows from $T_{4,2}(x-1,1,1)=12x(x+1)$.
The last row checks the example mentioned in \cite[Sec.~6]{E}.
\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}cccccr@{}}
\toprule
$n$ & $r$ & $a$ & $b$ & $t$ & $\T(-t,a,b)$\\
\midrule
6 & 3 & $1/2$ & 6 & $3/4$ & $-9675/64$\\
4 & 2 & 1 & 1 & $5/4$ & $-9/4$\\
4 & 2 & 2 & 2 & 2 & $-72$\\
\bottomrule
\end{tabular}
\end{center}
\newpage
\sect{Log-concave weights}\label{sec:q}
For a nonnegative sequence $f_0,\ldots,f_n$ with interval support,
let $w_k=f_kf_{n-k}$ and define Karp's polynomial by
\[
 Q_n^{a,b}(x)=\sum_{k=0}^n\binom nk w_k
 \bigl((x+a)_k(x+b)_{n-k}-(x)_k(x+a+b)_{n-k}\bigr).
\]
Reversing $k$ in the second product recovers the order in
\cite[Eq.~(3)]{K}. The following consequence includes strict inputs.

\begin{cor}\label{cor:q}
Suppose $0<a\le b$ and $f_k^2\ge f_{k-1}f_{k+1}$ for $1\le k<n$.
For $0\le t\le \min(a,1)$ the polynomial $Q_n^{a,b}(x-t)$
has nonnegative coefficients. If the entries are positive and all
log-concavity inequalities are strict, every coefficient through
degree $n-2$ is positive. The sharp bounds of Theorem~\ref{th:sharp}
remain valid on this strict class.
\end{cor}
\begin{proof}
The symmetric sequence $w$ is log-concave by multiplication of the
two reflected inequalities. It increases weakly up to the centre,
as is seen from the nonincreasing successive ratios on its positive
support and symmetry. The assertion is immediate if $w$ vanishes
identically. Writing $w_k$ as its initial value plus successive
increments up to $\min(k,n-k)$ gives the Abel decomposition
\cite[Thm.~1.1]{E}
\[
 Q_n^{a,b}(x)=\sum_{r=1}^{\lfloor n/2\rfloor}
       (w_r-w_{r-1})\T(x,a,b).
\]
The full sum multiplying $w_0$ cancels by the binomial identity.
Theorem~\ref{th:main} applies term by term. For positive strict input
$w_1>w_0$, so the $r=1$ term alone supplies all degrees.

For sharpness take any block with $\T(-\eta,a,b)<0$ from
Section~4. For $0<\varepsilon<1$ use
\[
 f_k=\varepsilon^{\operatorname{dist}(k,[r,n-r])}
            \exp(-\varepsilon k^2),\qquad 0\le k\le n.
\]
The distance to an interval is convex, so $\log f_k$ is strictly concave.
As $\varepsilon\downarrow0$, $w_k$ tends to the indicator of $[r,n-r]$.
Consequently $Q_n^{a,b}(-\eta)<0$ for all sufficiently small
$\varepsilon$, excluding every shift $t\ge\eta$.
\end{proof}

\smallskip
\noindent{\small\textbf{Verification and authorship.}
The accompanying \texttt{verify.py} checks \eqref{eq:transfer} over
an integer polynomial ring and tests numerical instances using exact
fractions. The proofs are independent of those checks. OpenAI Codex
derived the arguments and wrote this manuscript and the code at the
request of boring. No independent human verification is claimed.}

\end{document}